%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,top=1.13in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.53,0.18,0.095}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={The Limits of Low-Degree Estimation under Gaussian Noise},pdfauthor={Akram Younso (project director) and OpenAI Codex}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pbb}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\lin}{\mathrm{lin}}
\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\numberwithin{equation}{section}
\newcommand{\Lo}{\mathrm L}
\newcommand{\St}{\mathrm S}
\newcommand{\Bu}{\mathrm B}

\newcommand{\gap}{\Delta}
\newcommand{\high}{\Theta}

\newcommand{\proj}{\Pi}

\newcommand{\Pol}{\mathcal P}
\newcommand{\grade}{\mathrm{P}}

\newcommand{\fct}[2]{(#1)_{\underline{#2}}}
\begin{document}
\input{intro}
\input{comparison}
\input{graded}
\input{strong}
\input{obstruction}
\input{bodies}
\input{rates}
\input{slope}
\input{moments}
\input{lipschitz}

\input{criterion}

\input{refs}
\par\medskip\noindent\textbf{Research support.}
We welcome support from AI research laboratories for model access and computing time to extend this work and its formal verification.
\end{document}

%% file: intro.tex
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries PROBABILITY \quad / \quad APPROXIMATION THEORY}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{14pt}\noindent{\color{ink}\raggedright\huge\bfseries The Limits of Low-Degree Estimation under Gaussian Noise\par}\par\vspace{9pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{4pt}
\noindent{\small\color{muted}Akram Younso \quad Project director and contact \quad
\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}\par
\noindent{\small\color{muted}OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\par\vspace{10pt}
\noindent\textbf{Abstract.}
How well do polynomials of a noisy observation approximate the best
estimator? We construct isotropic convex bodies in increasing dimension
and a unit linear observable for which every polynomial of degree up to
$c\log n$ is asymptotically no better than linear regression.
At each fixed Gaussian noise variance $t>0$, the excess mean square
error over the optimal estimator is at least
\[
      \frac{t^2e^{-t/4}}{(1+t)(1+t-e^{-t/4})}-o(1).
\]
The absolute remainder is uniform in the noise variance. A centrally symmetric construction replaces $e^{-t/4}$ throughout the fraction by $e^{-t/2}$. In particular no
dimension-free rate tending to zero holds for this problem under
isotropic log-concavity.

For strongly log-concave inputs we prove a sharp inequality controlling
all polynomial degrees simultaneously by derivatives of arbitrary
order. It gives Gaussian exponential decay in the degree for signals
orthogonal to low-degree input polynomials. At the output, the worst
squared error decays as $\exp(-\Theta(\sqrt m))$ at fixed noise.
A linear signal on an interval already requires this slower rate.
We give bounds joint in degree and noise, and a dimension-free expansion
of the entire conditional expectation quadratic form at low
signal-to-noise ratio. For classes closed under powers and normalized
Gaussian smoothing, exponential suppression of high-degree input
signals at one noise level characterizes the Gaussian approximation
rate.

\section{Two polynomial approximations}\label{sec:intro}
Let $X$ have law $\mu$ on $\R^n$. Observe
\[
 Y=X+\sqrt t\,G,\qquad t>0,\quad G\sim N(0,I_n)
\]
with $G$ independent. Write $\nu$ for the law of $Y$ and
$A_t h(y)=\E[h(X)\mid Y=y]$. Let $\Pol_m$ denote polynomials of total
degree at most $m$. The projections $\proj_{\le m}$ are orthogonal,
with respect to the input or output law as indicated. Write
$\grade_j=\proj_{\le j}-\proj_{\le j-1}$, with $\proj_{\le-1}=0$.
All the measures below have exponential moments in a neighborhood of
zero, so polynomials are dense in $L^2$. Indeed the Laplace transform
of a function orthogonal to polynomials, integrated against its law,
vanishes near zero by analyticity. Uniqueness gives the assertion.

For a centered $h(X)$ of variance one consider
\begin{align}
 \gap_m(\mu,h,t)
 &=\inf_{p\in\Pol_m}\E(h(X)-p(Y))^2
       -\E(h(X)-A_t h(Y))^2 \notag\\
 &=\|(I-\proj_{\le m}^{\nu})A_t h\|_2^2 .\label{eq:gap}
\end{align}
Two operator norms arise. We square both.
\begin{equation}\label{eq:two}
 \gap_m(\mu,t)=\|(I-\proj_{\le m}^{\nu})A_t\|^2,\qquad
 \high_m(\mu,t)=\|A_t(I-\proj_{\le m}^{\mu})\|^2.
\end{equation}
The first measures the worst error from restricting the estimator.
The second measures how much information can survive for an input
signal orthogonal to every polynomial of degree at most $m$.
The adjoint is $P_t g(x)=\E g(x+\sqrt tG)$. Since $P_t$ preserves
$\Pol_m$, one has $\high_m\le\gap_m$. The two can be far apart.

\smallhead{Classes}
Let $\Lo$ denote isotropic log-concave laws in all dimensions, with
mean zero and covariance $I$, and $\Bu\subset\Lo$ the uniform laws
on convex bodies. Let $\St$ comprise all $1$-strongly log-concave
laws, with density proportional to $e^{-|x|^2/2-W(x)}$ for convex
$W$, possibly extended-valued. There is no covariance normalization
in $\St$. Write the class in place of $\mu$ for the supremum over
the class. A superscript $\lin$ on $\gap_m$ restricts $h$ to
standardized linear observables. Put $M=m+1$ and define
\[
  F(M,t)=M\log(1+t/M),\qquad
  H(M,t)=M\log(1+\sqrt{t/M}).
\]

\begin{thm}[Dependence on degree and noise]\label{thm:rates}
There exist absolute constants $c,C>0$ with the following properties.
For $m\ge0$, $t>0$,
\begin{equation}\label{eq:Lrate}
 e^{-C F(M,t)} \le \high_m(\Lo,t)
       \le \gap_m(\Lo,t)\le e^{-c F(M,t)} .
\end{equation}
For $t\ge1$ the same lower bound holds for
$\gap_m^{\lin}(\Bu,t)$. For the strongly log-concave class,
\begin{align}
 \high_m(\St,t)&=(1+t)^{-M} && (t>0),\label{eq:strong-input}\\
 e^{-C H(M,t)} &\le \gap_m^{\lin}(\St,t)
    \le\gap_m(\St,t)\le e^{-c H(M,t)}
                      && (t\ge1).\label{eq:strong-output}
\end{align}
For every fixed $t>0$, the negative logarithms of both output errors
in \eqref{eq:strong-output} have order $\sqrt{M}$ as $M\to\infty$.
\end{thm}

For a standard Gaussian prior the two quantities in \eqref{eq:two}
are identical, by Hermite expansion. In \eqref{eq:strong-output}
the lower bound comes from a compactly supported scalar prior.

\begin{thm}[A single coordinate on convex bodies]\label{thm:body}
There are an absolute $c_0>0$ and isotropic convex bodies in
dimensions $n\to\infty$ for which, writing $X$ for a uniform point
and $T=X_1$, the following holds for each fixed $t>0$.
With $m=\lfloor c_0\log n\rfloor$,
\begin{align}
 \inf_{p\in\Pol_m}\E(T-p(Y))^2&=\frac{t}{1+t}+o(1),\label{eq:bestpoly}\\
 \limsup_{n\to\infty}\E(T-\E[T\mid Y])^2
   &\le \frac{t}{1+t}-\frac{t^2e^{-t/4}}{(1+t)(1+t-e^{-t/4})}.
                                                   \label{eq:bestbayes}
\end{align}
The bodies and the chosen coordinate are independent of $t$.
\end{thm}

The degree may grow while the answer for polynomial estimators
remains that of the best linear estimator. The statement concerns
a class of estimators. It gives no running-time lower bound for
unrestricted procedures. For each fixed body and noise variance,
the error in \eqref{eq:gap} does tend to zero by polynomial density.

\begin{thm}[All degrees and derivative orders]\label{thm:hermite}
Suppose $\dd\mu\propto e^{-\kappa|x|^2/2-W(x)}\dd x$ for convex
$W$ and $\kappa>0$. For every integer $r\ge1$,
\begin{equation}\label{eq:hermite}
       \sum_{j\ge r} \fct{j}{r}\|\grade_j^\mu f\|_2^2
         \le \kappa^{-r}\E_\mu\|D^r f\|_{\HS}^2 ,
          \qquad \fct{j}{r}=j!/(j-r)! .
\end{equation}
It suffices that $f$ belong to the completion of smooth compactly
supported functions for the Sobolev norm through order $r$.
All coefficients are sharp simultaneously. For every $h\in L^2(\mu)$,
\begin{equation}\label{eq:posterior}
            \|A_t h\|_2^2\le
     \sum_{j\ge0}(1+\kappa t)^{-j}\|\grade_j^\mu h\|_2^2 .
\end{equation}
Both inequalities are identities for the Gaussian with covariance
$\kappa^{-1}I$.
\end{thm}

\smallhead{Prior work and method}
Bizeul and Klartag \cite{BK} proved the sharp first-derivative
bound for each approximation error separately. Section~\ref{sec:lipschitz}
explains how taking powers gives the summed bound at $r=1$.
For all orders we use the curvature estimate for compatible symmetric
tensor fields proved by Balasubramanian and Kasiviswanathan
\cite{BaK}. Our step is to propagate degree weights through the
centered primitives. It is important to use the polynomial filtration
inside the compatible fields.

Alghamdi and Calmon \cite{AC,AC2} studied scalar polynomial estimation
and the recovery of information from moments. Klartag and Ordentlich
\cite{KO} studied contraction under heat flow. Li and Zadik \cite{LZ}
relate functional inequalities, Gaussian estimation and the
low-degree method of Schramm and Wein \cite{SW}. Our estimates compare
the two placements of the polynomial projection in \eqref{eq:two}.
Section~\ref{sec:expansion} gives an operator expansion with a
factorial remainder uniform over dimensions and log-concave inputs.

The construction in Theorem~\ref{thm:body} uses the small-Hessian
suspension of Bizeul, Klartag and Lehec \cite{BKL}. Two further steps
are needed. A Gaussian shift estimate controls all polynomials of
growing degree even when they use the noisy suspended coordinate.
A comparison of statistical experiments then allows us to add the
coordinates needed for a uniform body without losing the gap.

%% file: comparison.tex
\section{A bound using only two variance constants}\label{sec:comp}
The next argument uses no curvature estimate.
Suppose polynomials satisfy
\begin{equation}\label{eq:PD}
  \Var_\mu u\le P\E_\mu|\nabla u|^2,\qquad
  \Var_\mu u\le D\E_\mu|\nabla u|^2
       \quad\text{if }\E_\mu\nabla u=0 ,
       \qquad 0<D\le P .
\end{equation}
We assume a full-dimensional law with a finite exponential moment.
On $\Lo$ one may take universal $P,D$ by the KLS theorem
\cite{SZ,BKL,BaK}. For example $P=D=25$ suffices by \cite{BaK}. In fact one can take $P=25$ and $D=24$ by the mean-gradient identity of \cite[Theorem 1.1]{Companion}. This improves the denominator in \eqref{eq:trunc} for every $m\ge1$. The argument below also works without this refinement.
We keep the two constants separate. Set
\[
 b_j=\frac{t^j}{j!},\qquad B_k=\sum_{j=0}^k b_j D^{-j}.
\]

\begin{prop}\label{prop:univ}
For all $m\ge0$ one has
\begin{equation}\label{eq:trunc}
 \high_m(\mu,t)\le\gap_m(\mu,t)
 \le\left[B_m+\frac{D}{P}\frac{(t/D)^{m+1}}{(m+1)!}\right]^{-1}.
\end{equation}
For $P=D$ the right side is at most $(1+t/(PM))^{-M}$.
\end{prop}

\begin{proof}
For polynomial $g$ put $f=P_tg$. Expanding in orthogonal Hermite
polynomials conditionally on $X$ gives the exact formula
\begin{equation}\label{eq:fock}
 \|g\|_{L^2(\nu)}^2=\mathcal H_t(f,f),\qquad
 \mathcal H_t(f,r)=\sum_{j\ge0} b_j
                    \E_\mu\ip{D^j f}{D^j r}.
\end{equation}
Indeed, for a multi-index $\beta$ the normalized Hermite coefficient
of $g(x+\sqrt t G)$ is
$t^{|\beta|/2}\partial^\beta f(x)/\sqrt{\beta!}$ by Gaussian
integration by parts. The Hilbert--Schmidt inner product in
\eqref{eq:fock} sums over ordered indices. We use $D^0 f=f$.
On each $\Pol_k$ the heat operator is invertible, since it is the
identity plus an operator lowering degree. By polarization,
$g\perp\Pol_m$ in $L^2(\nu)$ is equivalent to
$\mathcal H_t(f,r)=0$ for all $r\in\Pol_m$.

Put $a_j=\E_\mu\|D^j f\|_{\HS}^2$ and $S_k=\sum_{j=0}^k b_j a_j$.
For $1\le k\le m$ let $r$ be the polynomial of degree at most $k$
with $\E D^j r=\E D^j f$ for $0\le j\le k$. This triangular
system is solved starting at the highest degree. Write $u=f-r$.
By \eqref{eq:PD}, applied componentwise,
\[
 \E\|D^j u\|^2\le D^{k-j}\E\|D^k u\|^2
      =D^{k-j}(a_k-|\E D^k f|^2) \qquad (j<k).
\]
Since $\mathcal H_t(f,r)=0$, keeping the top term separate gives
\begin{align*}
 S_{k-1}+b_k|\E D^k f|^2
 &=\sum_{j<k}b_j\E\ip{D^j f}{D^j u}\\
 &\le \bigl(S_{k-1}D^k B_{k-1}
                     (a_k-|\E D^k f|^2)\bigr)^{1/2}.
\end{align*}
In particular $S_{k-1}\le D^kB_{k-1}a_k$. Consequently
$S_k/B_k\ge S_{k-1}/B_{k-1}$, and $S_m\ge B_m a_0$.

For the last step use the polynomial matching the means through
order $m$. Now $\E\|D^m u\|^2\le P a_{m+1}$, because the next
derivative may have nonzero mean. The lower orders still have the
factor $D$ per step. Thus
\[
 S_m=\sum_{j\le m} b_j \E\ip{D^j f}{D^j u}
        \le (S_m D^m B_m P a_{m+1})^{1/2}.
\]
It follows that $a_{m+1}\ge a_0/(P D^m)$ whenever $a_0>0$.
Adding the last term proves \eqref{eq:trunc} for the adjoint
$P_t$ on the complement of $\Pol_m$. Polynomial density, followed
by subtraction of the low-degree projection, proves the full result.
The last assertion follows by comparing binomial coefficients with
$M^j/j!$.
\end{proof}

The proof explains why subtracting an ordinary Taylor polynomial at
a point would be problematic in high dimension. Matching jets
\emph{in mean} centers all the derivatives at once, while orthogonality
is taken in the observation norm \eqref{eq:fock}. The two conditions
refer to different laws.

%% file: graded.tex
\section{A comparison with the Hermite decomposition}\label{sec:graded}

We give the argument in two parts. The analytic input is an estimate
for an adjoint of the gradient. The passage from that estimate to
all polynomial degrees is a Hilbert space argument.

\subsection{Centered primitives}
First suppose $\mu$ has smooth potential $V$ on $\R^n$ satisfying
$\kappa I\preceq D^2V\preceq b I$ for some $b<\infty$.
For $q\ge0$ write $\mathcal U_q$ for the closed subspace of
$L^2(\mu;\operatorname{Sym}^q\R^n)$ whose distributional gradient
is symmetric in all $q+1$ slots. Thus $\mathcal U_0=L^2(\mu)$.
Use the ordinary Euclidean norm on ordered tensor entries.
Write $B_q u$ for the unique centered primitive of $u\in\mathcal U_{q+1}$
in $\mathcal U_q$, so $\nabla B_q u=u$.
We use the following estimate, with the input $u$ allowed a constant part,
\begin{equation}\label{eq:primitive}
 \|B_q u\|_2^2\le
 \sup_{F\in\mathcal U_{q+1}\cap H^1}
 \{2\ip{u}{F}_{L^2}-\|\nabla F\|_2^2-\kappa\|F\|_2^2\}.
\end{equation}

For precision we record how \eqref{eq:primitive} follows from the
compatible-tensor results of \cite{BaK}. Section and lemma numbers
refer to version 3. Existence and uniqueness of the centered primitive
are Lemma B.1. On $F=D^{q+1}\psi$, $\psi\in C_c^\infty$, let $S_q F$
be the projection of the weighted divergence (with the adjoint sign)
onto the centered fields in $\mathcal U_q$. Lemma 4.1 there gives
\[
  \|S_q F\|_2^2\ge\|\nabla F\|_2^2+\kappa\|F\|_2^2.
\]
By their Lemma 5.1 the range of these $S_q F$ is dense in the centered
fields. Hence the supremum of
$2\ip{B_q u}{S_q F}_{L^2}-\|S_q F\|_2^2$
over those tests equals $\|B_q u\|_2^2$. The pairing equals
$\ip{u}{F}_{L^2}$ by integration by parts. Enlarging the test class
gives \eqref{eq:primitive}. This use of the three lemmas does not
require isotropy. The curvature estimate uses only the bounds on
$D^2V$, the primitive uses a finite Poincar\'e constant, and the density
argument uses local regularity and cutoffs. No identification of the
covariance with the identity enters these arguments.

Within $\mathcal U_q$ let $E_{q,k}$ be the subspace of polynomial
fields of degree at most $k$, and let $P_{q,k}$ be the orthogonal
projection onto $E_{q,k}\ominus E_{q,k-1}$. Use $E_{q,-1}=0$.
Let $R_{q,k}$ project onto $E_{q,k-1}^\perp$, including $R_{q,0}=I$.
The key property is
\begin{equation}\label{eq:triangular}
       B_q E_{q+1,k}\subset E_{q,k+1}.
\end{equation}
For polynomial input this follows by integrating the last index on
the line segment from $0$ to $x$ and subtracting the mean.
Full symmetry of the derivative ensures that the result differentiates
to the input.

\subsection{Passing from curvature to degree}
For $l\ge0$ we prove at once for every $q$ and
$F\in\mathcal U_q\cap H^1$ that
\begin{equation}\label{eq:truncated-number}
      \kappa\sum_{k=1}^l\|R_{q,k}F\|_2^2
             \le\|\nabla F\|_2^2.
\end{equation}
This holds for $l=0$. Given the statement at $l$, apply it to the
fields on the right of \eqref{eq:primitive}. Maximizing separately
over the orthogonal spaces and allowing all square-integrable fields
gives
\[
 \kappa\|B_q u\|_2^2
   \le \sum_{j=0}^{l-1}\frac{\|P_{q+1,j}u\|_2^2}{1+j}
           +\frac{\|R_{q+1,l}u\|_2^2}{1+l}.
\]
For $0\le k\le l$,
\[
 R_{q,k+1} B_q u=R_{q,k+1} B_q R_{q+1,k}u
\]
by \eqref{eq:triangular}. Apply the preceding upper bound to
$R_{q+1,k}u$ and sum over $k=0,\ldots,l$. A term of degree $j<l$
is counted exactly $1+j$ times, and the last remainder is counted
$1+l$ times. Thus
\[
      \kappa\sum_{k=1}^{l+1}\|R_{q,k}B_q u\|_2^2\le \|u\|_2^2.
\]
Taking $u=\nabla F$, so $B_q u=F-\E F$, proves the induction step.

Letting $l$ increase proves the summed inequality at order one.
It also shows that $H^1$ fields in $\mathcal U_q$ lie in the closed
span of their polynomial fields. Every $L^2$ field used as an input
below can be approximated in that span. In fact Lemma B.1 of
\cite{BaK} gives density of the compatible Sobolev domain.
For the scalar conclusion it would suffice to work only with
derivatives of smooth compactly supported functions.

We now use the same tail estimate with weights. Let $w(0)=0$ and
$w(k)$ be nonnegative and nondecreasing. Sending $l$ to infinity
in the bound on $B_q$ and using \eqref{eq:triangular} gives
\[
 \kappa\|R_{q,k+1}B_q u\|_2^2\le
             \sum_{j\ge k}\frac{\|P_{q+1,j}u\|_2^2}{1+j}.
\]
Multiply by $w(k+1)-w(k)$ and sum over $k\ge0$. This yields
\begin{equation}\label{eq:weight}
 \kappa\sum_{i\ge1}w(i)\|P_{q,i} F\|_2^2
 \le\sum_{j\ge0}\frac{w(j+1)}{j+1}\|P_{q+1,j}\nabla F\|_2^2 .
\end{equation}
For $w(i)=\fct{i}{r}$, defined as zero at $i<r$, the new weight
is exactly $\fct{j}{r-1}$. Use $\fct{j}{0}=1$. Applying
\eqref{eq:weight} successively to $f,\nabla f,\ldots,D^{r-1}f$
proves \eqref{eq:hermite}. Replacing the intermediate projections by
componentwise polynomial projections would lose the identity
\eqref{eq:triangular}.

\subsection{General potentials and Gaussian noise}
For general $W$ use its closed convex representative. Approximate
by the increasing Lipschitz convex infima
$W_l(x)=\inf_z(W(z)+l|x-z|)$, for large $l$, and convolve $W_l$
with a symmetric smooth compactly supported mollifier of radius $l^{-2}$.
The error from the last step is $O(l^{-1})$. Each smoothed function
has bounded Hessian. An affine minorant of $W$ gives a common affine
lower bound on the approximants. Consequently the densities converge
with all moments after normalization. For compactly supported smooth
$f$, each fixed polynomial projection norm converges by inversion
of the positive definite moment matrix. First pass to the limit
in a finite sum in \eqref{eq:hermite}, then increase its length.
Approximation in the indicated Sobolev norm proves the asserted domain.
In particular polynomial tests are allowed by cutoff.

For polynomial $g$ use \eqref{eq:hermite} in \eqref{eq:fock} with
$f=P_tg$. The binomial formula gives
\begin{equation}\label{eq:heat-grade}
 \|g\|_2^2\ge
    \sum_{j\ge0}(1+\kappa t)^j\|\grade_j^\mu P_t g\|_2^2 .
\end{equation}
Pair $P_tg$ with $h$ and apply weighted Cauchy--Schwarz.
Density gives \eqref{eq:posterior}. For a Gaussian, differentiating
the normalized Hermite basis gives equality at each derivative
order. Equivalently the conditional expectation sends normalized
Hermite polynomials to the corresponding normalized polynomials
of the output law with multiplier $(1+\kappa t)^{-j/2}$ in degree $j$.
This finishes Theorem~\ref{thm:hermite} and proves
\eqref{eq:strong-input}.

%% file: strong.tex
\section{How well can the estimator be approximated?}\label{sec:strong}
Throughout this section $\mu\in\St$. We prove the two sides of
\eqref{eq:strong-output}.

\subsection{Posterior derivatives}
For a probability $\rho$ with a finite exponential moment define
the symmetric Appell tensors
\begin{equation}\label{eq:appell}
 \mathcal A_j^\rho(x)=D_z^j
        \left.\left(\frac{e^{z^\top x}}{\E_\rho e^{z^\top X}}\right)
                           \right|_{z=0}.
\end{equation}
They have no factorial normalization. The tensor is centered for
$j>0$ and its derivative in $x$ contracts one of its slots, with
factor $j$. For any law with Poincar\'e constant at most $b$,
applying the variance bound successively to a contraction with a
fixed unit tensor and to its derivatives gives
\begin{equation}\label{eq:appellbound}
  \|\E_\rho h\,\mathcal A_j^\rho\|_{\HS}^2
       \le (j!)^2 b^j\Var_\rho h \qquad(j\ge1).
\end{equation}
Indeed, all derivatives below order $j$ of this polynomial contraction
are centered and the last derivative is $j!$ times the symmetric
part of the tensor. Dualizing the scalar pairing proves the claim.

The posterior $\rho_y=\operatorname{Law}(X\mid Y=y)$ has curvature
at least $1+1/t$. Its Poincar\'e constant is at most $t/(1+t)$
by \eqref{eq:hermite}. The output law $\nu$ has curvature at least
$1/(1+t)$. This follows by completing the square and integrating
a log-concave function using Pr\'ekopa's theorem \cite{Prekopa}.
Differentiation of the posterior at $y$ gives
\[
           D^j A_t h(y)=t^{-j}\E_{\rho_y}h\,\mathcal A_j^{\rho_y}.
\]
In fact the conditional law at $y+v$ is the exponential tilt of
$\rho_y$ with parameter $v/t$. For bounded $h$ the differentiations
are justified by Gaussian tails on compact sets of parameters.
By \eqref{eq:appellbound} and total variance,
\[
 \E_\nu\|D^j A_t h\|^2
    \le \frac{(j!)^2}{(t(1+t))^j}\E_\nu\Var_{\rho_y}h
    \le \frac{(j!)^2}{(t(1+t))^j}\Var_\mu h.
\]
Cutoffs now justify the Sobolev domain in Theorem~\ref{thm:hermite}.
Alternatively, for bounded $h$ all the indicated derivatives are
bounded. Applying the theorem at the output, then passing by $L^2$
approximation to all targets, proves
\begin{equation}\label{eq:factorial}
       \gap_m(\mu,t)\le
       \min\left\{(1+t)^{-1},
             \min_{1\le j\le M}\frac{(j!)^2}{\fct{M}{j}\,t^j}\right\}.
\end{equation}
The first term follows from \eqref{eq:posterior} on centered functions.

For $1\le t\le M$ take $j=\lfloor\sqrt{Mt}/4\rfloor$ when
$\sqrt{Mt}\ge8$. The second term is at most
$(2j^2/(Mt))^j\le8^{-j}$. The first term handles the bounded range.
For $t\ge M$, taking $j=M$ gives $M!/t^M$. For $M\ge2$,
$M!\le M^M 2^{-\lfloor M/2\rfloor}$ and the case $M=1$ again
uses the first term. This proves the claimed upper bound. The same
choice $j=\lfloor\sqrt{Mt}/4\rfloor$ works for fixed $0<t<1$
once $M$ is sufficiently large.

\subsection{An interval with explicit Hermite coefficients}
For $t\ge1$ let the prior have density
\begin{equation}\label{eq:cos}
     c_t e^{x^2/(2t)}\cos(\pi x/2)\one_{\{|x|\le1\}}.
\end{equation}
The curvature is at least $\pi^2/4-1/t>1$. We first estimate $X$
itself. Dividing by its standard deviation can only increase the
squared error. Put $a_k=(k+1/2)\pi$. The conditional mean at $Y=y$
is $L(y/t)$, where
\begin{equation}\label{eq:L}
 L(z)=\frac{\dd}{\dd z}
             \log\!\int_{-1}^1 e^{zx}\cos(\pi x/2)\dd x
     =\sum_{k\ge1}\frac{2z}{z^2+a_k^2}.
\end{equation}
Indeed the integral is $\pi\cosh(z)/(z^2+a_0^2)$ and the product
for $\cosh$ cancels its first factor. The output density relative
to $N(0,t)$ is
$\E \exp(yX/t-X^2/(2t))\ge e^{-1/2}$ by symmetry.
It suffices to bound the approximation error under that Gaussian.

Let $n$ be the smallest odd integer at least $M$, and write
$\mathrm{He}_n$ for the probabilists' Hermite polynomial. For a standard
normal $Z$ we have
\begin{equation}\label{eq:coefficient}
 \left|\E L(Z/\sqrt t)\frac{\mathrm{He}_n(Z)}{\sqrt{n!}}\right|
   =\frac{2\sqrt t}{\sqrt{n!}}\sum_{k\ge1}
       \int_0^\infty s^n e^{-s^2/2-a_k\sqrt t\,s}\dd s .
\end{equation}
Use $\int_0^\infty e^{-a v}\sin(vz)\dd v=z/(z^2+a^2)$, put
$v=\sqrt t\,s$, and take the imaginary part of
$\E e^{isZ}\mathrm{He}_n(Z)=(is)^n e^{-s^2/2}$. All terms have
the same sign. The series in \eqref{eq:L} is dominated on the real
line by $2|z|\sum_{k\ge1}a_k^{-2}$, so one may first argue with
finite sums. This coefficient is unaffected by subtracting any
polynomial of degree at most $m$.

Retain only $k=1$. If $1\le t\le n$, integrate over
$[\sqrt n,\sqrt n+1]$. Stirling's bound
$\sqrt{n!}\le C n^{1/4}(n/e)^{n/2}$ gives a lower bound
$\exp(-C\sqrt{nt})$ for \eqref{eq:coefficient}.
If $t\ge n$, integrate over $[n/(2\sqrt t),n/\sqrt t]$ instead.
The coefficient is at least $e^{-Cn}(n/t)^{n/2}$.
Squaring and using $M\le n\le M+1$ proves the lower estimate in
\eqref{eq:strong-output} with absolute constants. For $0<t<1$
use $\sqrt t$ times the prior in \eqref{eq:cos} at noise variance
one. Its curvature is at least one, and scaling both observation
and signal, then standardizing the signal, gives exactly the same
approximation problem at variance one.

%% file: obstruction.tex
\section{Hiding a nonlinear signal in one coordinate}\label{sec:obstruction}
We give a quantitative construction. It has two scales. A single
variable supplies the signal, which has very little projection on
low-degree polynomials. An average of many copies can then be added
as a coordinate of a log-concave vector. Its noisy observation is
available to the estimator and must be taken into account.

\subsection{The cost of observing the additional coordinate}
Take independent copies $X_1,\ldots,X_N$ of an isotropic random
vector $X$. Let $h=h(X)$ be centered, of variance one and bounded
by $B\ge1$. Suppose $\E Xh=0$. Independently take a centered random
variable $\xi$ of variance $v$ and write
\[
  a=(1+v)^{-1/2},\qquad
  T=a\left(N^{-1/2}\sum_{i=1}^N h(X_i)+\xi\right).
\]
The vector $(X_1,\ldots,X_N,T)$ is isotropic. Its observations at
noise variance $t$ are $Y_i=X_i+\sqrt t G_i$ and $S=T+\sqrt t G_0$,
with independent standard Gaussian noises. In the next lemma $G_0$
is scalar. Set $b=\|\proj^\mu_{\le m}h\|_2$.

\begin{lem}\label{lem:shift}
If $B/\sqrt{Nt}\le1$, every polynomial $p=p(Y_1,\ldots,Y_N,S)$ of
degree at most $m$ satisfies
\[
  |\E[(T-S/(1+t))p]|
     \le C_t\bigl(b+\sqrt v+B^2/\sqrt N\bigr)\|p\|_2 .
\]
Here $C_t$ depends only on $t$. The same conclusion holds for any
square-integrable $p$ which is polynomial of degree at most $m$ in
each $Y_i$ separately, with bounded measurable coefficients in $S$.
\end{lem}
\begin{proof}
Put $h_i=h(X_i)$, $r_i=(\proj_{\le m}^\mu h)(X_i)$,
$k_i=h_i-r_i$ and $d_i=a h_i/\sqrt N$.
Write $p^-$ for $p$ with $S$ replaced by $S-d_i$ when the index
is $i$. Conditional on variables other than $(X_i,G_i)$, the last
argument of $p^-$ is fixed. Averaging over $G_i$ gives a polynomial in
$X_i$ of degree at most $m$, so $\E k_i p^-=0$. A Gaussian shift
in $G_0$ gives, with $u_i=d_i/\sqrt t$,
\[
 \E k_i p=\E k_i p\big(1-e^{-u_iG_0-u_i^2/2}\big).
\]
For $|u|\le1$,
$\E(1-e^{-uG_0-u^2/2}-uG_0)^2=e^{u^2}-1-u^2\le C u^4$.
Consequently
\begin{equation}\label{eq:leave}
 \left|\frac{a}{\sqrt N}\sum_i\E k_i p
     -\frac{a^2}{\sqrt t}\E\left[G_0 p\,\frac1N\sum_i k_i h_i\right]\right|
       \le \frac{C B^2}{t\sqrt N}\|p\|_2 .
\end{equation}
This bound follows by Cauchy--Schwarz on the product space, since
$\|k_i\|_2\le1$ and the shift depends only on $X_i$.

The average in \eqref{eq:leave} has mean $1-b^2$ and standard
deviation at most $B/\sqrt N$. It is independent of $G_0$.
The omitted parts of $T$, namely $aN^{-1/2}\sum r_i+a\xi$, have
norm at most $b+\sqrt v$. Since $1-a^2(1-b^2)\le b^2+v$ and is at most
one, these estimates give
\[
       |\E (T-G_0/\sqrt t)p|
          \le C_t(b+\sqrt v+B^2/\sqrt N)\|p\|_2.
\]
Use $T-S/(1+t)=t(T-G_0/\sqrt t)/(1+t)$.
\end{proof}

For $m\ge1$ linear regression of $T$ uses $S/(1+t)$. If the
right-hand coefficient in the lemma tends to zero, the improvement
in mean square error by the entire polynomial space is $o(1)$,
by the projection theorem. At the same time let $g(Y_i)$ be centered
of variance one and put $r=(\E h(X_i)g(Y_i))^2$. The extra statistic
$Z=N^{-1/2}\sum_i g(Y_i)$ has variance one and its covariance with
both $S$ and $T$ is $a\E hg$. Subtracting its projection on $S$ and
using ordinary linear regression on the residual improves the error by
\begin{equation}\label{eq:gain}
         J_t(a^2r),\qquad
         J_t(w)=\frac{t^2 w}{(1+t)(1+t-w)} .
\end{equation}
In particular the optimal estimator has at least this improvement.

\subsection{A tail at distance proportional to the degree}
We use the polynomial reverse H\"older bound
\begin{equation}\label{eq:hyper}
       \|p\|_4\le A^m\|p\|_2\qquad(p\in\Pol_m)
\end{equation}
under any log-concave law, with absolute $A>1$. See
\cite[Proposition 2.3]{BLearn} and the references there.
Fix $L=Km$ with $K$ a sufficiently large absolute constant, and
$w=\sqrt L$. Let $U$ have density proportional to
\[
             \exp(-u-u^2/(2L^4))\one_{\{0\le u\le 2L\}}.
\]
Write $X=(U-\E U)/\sigma$, where $\sigma^2=\Var U\to1$.
Fix a nonzero nonnegative smooth function $\psi$ of compact support
in $(0,1)$ and define
\[
       f_L(u)=e^{u/2}\psi((u-L)/w).
\]
Subtract from $f_L(U)$ its affine projection on $1,X$, then normalize
in $L^2$ to obtain $h=h(X)$. As $m\to\infty$,
\begin{equation}\label{eq:block}
 \|\proj_{\le m}^\mu h\|_2\longrightarrow0,\qquad
  \|h\|_\infty+\|h''\|_\infty\le e^{C_1m}
\end{equation}
on the support, with $C_1$ absolute.
Indeed $\Pbb(U\ge L)\le C e^{-L}$. Pairing the normalized bump
with a unit polynomial gives an absolute value at most
$A^m(Ce^{-L})^{1/4}$ by \eqref{eq:hyper}. Take $K>4\log A+4$.
This also bounds the affine correction. The unnormalized squared norm
is asymptotic to $w\int\psi^2$ by change of variables, and two
differentiations give the remaining bound.

For fixed $t>0$ the statistic $g(Y)$ is the centered, normalized
version of $f_L(\E U+\sigma Y)=f_L(U+\sigma\sqrt t G)$. We claim
\begin{equation}\label{eq:tailcor}
                  \E h(X)g(Y)\ \longrightarrow\ e^{-t/8}.
\end{equation}
To see this, put $\beta=\sigma\sqrt t$. Divide the second moments
of $f_L(U)$, $f_L(U+\beta G)$ and their mixed moment by
$w\int\psi^2$. The limits in that order are
$1$, $\E e^{\sqrt tG}=e^{t/2}$ and $\E e^{\sqrt tG/2}=e^{t/8}$.
For fixed $G$ these follow by translation of the integration
variable and $\beta G/w\to0$. The inner integrals divided by $w$
are bounded by a constant times $e^{C_t|G|}$ by Cauchy--Schwarz
and the compact support of $\psi$. The support probabilities of
both bumps tend to zero, so their means are negligible compared to
their norms. This proves \eqref{eq:tailcor}.

\subsection{Log-concavity of the enlarged law}
Take $N=\lceil e^{C_2m}\rceil$ and let $\xi$ have Laplace density
$m e^{-m|s|}/2$. Write $V_0$ for the potential of $X$ on its
interval, choosing the additive constant so that its minimum is zero.
The joint potential of the $N$ copies and $T$ can be taken to be
\begin{equation}\label{eq:sus}
 V(x,s)=\sum_{i=1}^N V_0(x_i)
             +m\left|s/a-N^{-1/2}\sum_i h(x_i)\right|.
\end{equation}
As in \cite[Section 5]{BKL}, this is a maximum of two convex
functions provided
$m\|h''\|_\infty/\sqrt N\le \sigma^2/L^4$.
The condition follows from \eqref{eq:block} for all large $m$
on choosing $C_2>4C_1+2$. We also have $B^2/\sqrt N\to0$.
Lemma~\ref{lem:shift}, \eqref{eq:gain} and \eqref{eq:tailcor}
prove \eqref{eq:bestpoly}--\eqref{eq:bestbayes} for the log-concave
vector in dimension $N+1$ at degree $m$. In this construction
$\E V^2=O((N+1)^2)$, since the base potential at a random point
has bounded second moment and the last summand is $m|\xi|$.
The remaining issue is to make the prior uniform on a convex body.

%% file: bodies.tex
\section{Passing to a uniform convex body}\label{sec:body}
This step uses the observation noise. The radius of a high-dimensional
fiber can convey information about the potential of its base point.
We bound the information available after observing all the added
coordinates with noise.

\begin{lem}\label{lem:body}
Let $Z$ be isotropic in dimension $d$ with density proportional to
$e^{-V}$, where $V$ is nonnegative, convex, closed and
$\E V(Z)^2\le C d^2$. Let $T$ be a unit linear observable of $Z$.
For $k$ sufficiently large compared with $d^2$ there is an isotropic
uniform law in dimension $d+k$ and a standardized linear observable
$T_*$ of it with the following comparison. Use the same fixed noise
variance $t>0$ in both experiments and put
\[
           \delta=\min\{1,C_t d^{3/2}/\sqrt k\}.
\]
The two optimal mean square errors differ by $o(1)$ as
$\delta\to0$. For degree $m\ge1$ the same conclusion holds when
$A^{2m}\sqrt\delta\to0$, with $A$ as in \eqref{eq:hyper}.
The constants may depend on $C$. The construction is independent of
the noise and the degree.
\end{lem}

\begin{proof}
Let $R$ be independent, uniform on the ball of radius $\sqrt{k+2}$
in $\R^k$. Its covariance is $I$. Take the uniform law on
\[
 \left\{(z,u):\ V(z)+k|u|/\sqrt{k+2}\le k\right\}.
\]
This is a convex body for large $k$, by integrability and full
dimension. Its raw coordinates can be written
$(Z',\lambda(Z')R)$, where $\lambda(z)=(1-V(z)/k)_+$.
The base law of $Z'$ relative to the original law has density
$r/\E r$, where
\[
             r=e^V(1-V/k)_+^k\le1,\qquad
             0\le1-r\le 2 V^2/k .
\]
For $V\le k/2$ use the power series for $\log(1-V/k)$, and
above $k/2$ use $1-r\le1$. In particular the variation distance
between the bases is $O(d^2/k)$ and the relative density is at
most two for large enough $k/d^2$.

Put $b=\E Z'$, $S=\Cov Z'$, $\ell^2=\E\lambda(Z')^2$.
From Cauchy--Schwarz and the dimension-free fourth moments of
unit projections in \eqref{eq:hyper},
\[
  |b|+\|S-I\|_{\op}=O(d/\sqrt k),\qquad 1-\ell^2=O(d/k).
\]
For example $\|r/\E r-1\|_2=O(d/\sqrt k)$, which one pairs with
a unit linear functional or its square. The two coordinate blocks
have zero cross covariance. The whitened vector is therefore
\[
             \big(S^{-1/2}(Z'-b),\ell^{-1}\lambda(Z')R\big).
\]
Write $T=e^\top Z$, $|e|=1$. The standardization of $e^\top Z'$ is
a unit linear observable $T_*$ in the whitened coordinates.

Compare two joint laws of a raw scalar target and an observation.
For the first use $e^\top Z$ and the noisy version of $(Z,R)$.
For the second use $e^\top Z'$ and the noisy version of the
whitened vector. First change just $Z$ to $Z'$, incurring variation
distance $O(d^2/k)$. Then conditional on $(Z',R)$ compare the
Gaussian observations with their different means. The expected
length of the base shift is $O(d^{3/2}/\sqrt k)$. For the fiber it is
$O(d/\sqrt k)$ because $\E|R|\le\sqrt k$ and
$\E|\ell^{-1}\lambda(Z')-1|=O(d/k)$. The variation distance of
Gaussians with common covariance $t I$ is bounded by the distance
of their means divided by $\sqrt t$. Thus the two joint laws have
variation distance at most $\delta$ after increasing $C_t$.
The target was kept raw in this comparison. Its standardization
changes its $L^2$ norm by a factor $1+O(d/\sqrt k)$ and its mean by
$O(d/\sqrt k)$.

For clarity, bounded losses have expectations differing by at most
twice their bound times $\delta$. To compare Bayes risks, clip each
raw target to $[-L,L]$ and restrict estimators to the same interval.
The latter restriction preserves optimality. The uniform fourth
moments show that the $L^2$ clipping error is $O(1/L)$. Apply the
bounded-loss comparison with fixed $L$ and then let $L$ increase.
Distances in $L^2$ to a closed subspace are $1$-Lipschitz in the
target, which also handles standardization.

For polynomial risks, the two observation laws are log-concave.
Let $p$ be any polynomial of degree at most $m$, and let $q_i$
be its $L^2$ norm under observation law $i$. Integrating against the
absolute difference of the probability measures and applying
Cauchy--Schwarz and \eqref{eq:hyper} gives
\[
           |q_1^2-q_2^2|\le C A^{2m}\sqrt\delta\,(q_1^2+q_2^2).
\]
For the mixed moment of the raw target and $p$ the difference is
bounded by $C A^m\sqrt\delta\,(q_1+q_2)$, using the target fourth
moment as well. If $A^{2m}\sqrt\delta=o(1)$, the two polynomial
norms are uniformly equivalent with ratio $1+o(1)$. Taking the
supremum of the absolute mixed moment divided by the corresponding
norm therefore gives projection norms differing by $o(1)$.
Standardization again costs $o(1)$. Independent noisy coordinates
from $R$ do not change either risk in the first experiment, since
averaging a polynomial over them preserves its degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:body}]
Use \eqref{eq:sus} with $d=N+1$ and $k=d^6$. Then
$\delta=O_t(d^{-3/2})$. Increase $C_2$ if necessary so that
$A^{2m}\sqrt\delta\to0$. Since $\log(d+k)\sim 6C_2m$, the degree
$\lfloor c_0\log(d+k)\rfloor$ lies between $1$ and $m$ for large
$m$ if $0<c_0<1/(6C_2)$. The linear rule is always available.
Lemma~\ref{lem:body} gives both assertions after a rotation taking
the specified unit direction to the first coordinate.
\end{proof}

\begin{cor}\label{cor:bodyfixed}
For fixed $t>0$ and $m$, the supremum of $\gap_m^{\lin}$ over
isotropic log-concave laws equals its supremum over isotropic uniform
laws on convex bodies.
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:body} to each fixed law and let $k$ increase.
Taking the minimum of the potential to be zero, its second moment
is finite. Indeed a full-dimensional integrable log-concave density
has a potential bounded below by a positive multiple of $|x|$
minus a constant, so $\int e^{-V/2}<\infty$.
The constant $C$ in that lemma may depend on the fixed law here.
\end{proof}

In particular $k/d^3\to\infty$ suffices for the variation error to vanish at fixed noise. The weaker requirement on $k/d^2$ used to control normalization alone need not make the stated variation estimate small.

\subsection{Uniform noise bounds and central symmetry}
In Theorem~\ref{thm:body} let $R_n(t)$ denote the best polynomial risk at the indicated logarithmic degree, $B_n(t)$ the Bayes risk and $L(t)=t/(1+t)$. Write
\[J_t(r)=\frac{t^2r}{(1+t)(1+t-r)}.\]

\smallhead{Uniformity over all variances}

The original sequence satisfies
$$\sup_{t>0}|R_n(t)-L(t)|\to0,\qquad
\sup_{t>0}[B_n(t)-L(t)+J_t(e^{-t/4})]_+\to0.$$
These are absolute error statements. They do not give relative control of a gap tending to zero.

Indeed, both risks are nondecreasing. To use a rule for a noisier observation at a cleaner one, add independent Gaussian noise and then average the rule over that noise. Jensen's inequality controls risk and averaging preserves polynomial degree. Both risks lie between zero and $L(t)$. On a compact interval in $(0,\infty)$ use a finite partition on which the continuous benchmarks oscillate by less than $\varepsilon$. Bound the polynomial risk from below at left endpoints and the Bayes risk from above at right endpoints, then apply Theorem~\ref{thm:body} at each of those finitely many points. Near zero both errors are bounded by $L(t)$ since $0\le J_t(r)\le L(t)$ for $0\le r\le1$. Beyond a large $T$, the polynomial discrepancy is at most $1-R_n(T)$ and the positive Bayes discrepancy at most $\sup_{t\ge T}J_t(e^{-t/4})$. Their limiting upper bounds vanish as $T\to\infty$.

\smallhead{Centrally symmetric convex bodies}

There is a second sequence of isotropic, centrally symmetric convex bodies for which the same estimates hold with $e^{-t/2}$ replacing $e^{-t/4}$. In particular the guaranteed excess risk has a lower bound asymptotic to $2t/3$ as the variance decreases to zero after the dimension limit.

Use the same $L=Km$, $w=\sqrt L$ and smooth bump $\psi$ as in Section 5.2, now with
$$d\mu_U\propto e^{-|u|-u^2/(2L^4)}1_{[-2L,2L]}du,\quad
X=U/\sigma,\quad \sigma^2=\mathbb E U^2\to2.$$
Take the odd bump $F(u)=\operatorname{sgn}(u)e^{|u|/2}\psi((|u|-L)/w)$. It is smooth since it vanishes near zero. Remove the projection on $X$ and normalize to get $h(X)$. Oddness centers both $h$ and the noisy statistic $F(\sigma Y)$. The support probability is $O(e^{-L})$, so the reverse H\"older estimate gives the same $O(A^m e^{-L/4})$ projection bound for the normalized bump. Removing its linear part changes it by $o(1)$ in norm. The sup norm and second derivative still cost at most $\exp(C_1m)$.

For fixed displacement $b$, divide the second moments of $F(U),F(U+b)$ and their mixed moment by $w\int\psi^2$. The respective limits are $1,\cosh b,\cosh(b/2)$. Indeed the normalizer tends to two, the two tails contribute equally before shifting, and the shifted exponential on each tail contributes $e^{\pm b/2}$ per shifted factor. Opposite tails cannot overlap for fixed $b$ and large $L$. For the shifted square use $|u+b|-|u|\le |b|$ and the total support length at most $2w$ to bound the normalized integral by $C e^{|b|}$. Cauchy–Schwarz bounds the mixed integral. Thus at $b=\sigma\sqrt t G$ dominated convergence gives $1,e^t,e^{t/4}$, yielding correlation $e^{-t/4}$ and squared correlation $e^{-t/2}$.

The base potential minus $\sigma^2 x^2/(2L^4)$ is convex even at zero. The same Hessian budget for the smooth perturbation in \eqref{eq:sus} therefore gives convexity. Oddness of $h$ makes \eqref{eq:sus} invariant under simultaneous negation of the base and suspended coordinates. Its second moment remains $O((N+1)^2)$ by the exponential tails and the independent Laplace term. The body in Lemma~\ref{lem:body} is centrally symmetric, its barycenter is zero, and linear whitening and rotation preserve this symmetry. Lemma~\ref{lem:shift} and \eqref{eq:gain} now give the asserted fixed-variance bounds with the original dimension scaling after enlarging the absolute constants. The preceding monotonicity argument applies unchanged.

%% file: rates.tex
\section{Lower bounds at every noise level}\label{sec:rates}
We relate the restriction to linear targets to the input quantity
in \eqref{eq:two}. In this section the suprema allow arbitrary
dimension.

\begin{prop}\label{prop:linear}
For $m\ge1$ and $t>0$,
\begin{equation}\label{eq:linear}
       \gap_m^{\lin}(\Bu,t)\ge J_t\big(\high_m(\Lo,t)\big).
\end{equation}
Moreover $\gap_0^{\lin}(\Bu,t)=\gap_0(\Lo,t)$.
\end{prop}
\begin{proof}
Fix an isotropic log-concave input and a unit vector
$h\in L^2(\mu)$ perpendicular to $\Pol_m$. Choose a centered unit
statistic $g(Y)$ with squared correlation as close to
$\|A_t h\|_2^2$ as desired. It is enough to use smooth bounded $g$
up to constant shifts and normalization. We can approach the given
squared correlation with a base on compact convex support, a strictly
positive curvature floor and smooth bounded $h$ with bounded Hessian
on that support. To do so, first approximate $h$ by smooth compactly
supported functions in $L^2$. Restrict the law to a large closed ball,
multiply by $e^{-\alpha|x|^2/2}$ and normalize, and restore isotropy
by an affine change. Let the radius increase and $\alpha$ decrease
to zero. Polynomial moments converge. Subtract the projection on
$\Pol_m$ and normalize at each step. The projection coefficients
converge by the moment matrix formula, and the added polynomials
are smooth on the compact support. The Gaussian observations converge
jointly with the base for the fixed bounded continuous tests.
These approximations preserve $\E Xh=0$ when $m\ge1$.

Use the suspension of Section~\ref{sec:obstruction}, now with
Laplace rate tending to infinity and $N$ growing fast enough for
convexity and Lemma~\ref{lem:shift}. Here $b=0$. The polynomial
risk tends to $t/(1+t)$, whereas the Bayes risk is at most that value
minus the limiting gain in \eqref{eq:gain}. Corollary~\ref{cor:bodyfixed}
and optimization give \eqref{eq:linear}.

For $m=0$ we can suspend any centered unit $h$, permitting
$\E Xh\ne0$. Before whitening the covariance of the enlarged law
has base block $I$ and $T$ has variance one. In these coordinates
isotropic observation after whitening is equivalent to observation
with Gaussian noise having $t$ times the enlarged covariance.
In particular the noise on the old variables alone remains independent
across copies with covariance $tI$ per copy. The statistic
$N^{-1/2}\sum_i g(Y_i)$ has squared correlation $a^2(\E hg)^2$
with $T$, which after whitening is still a unit linear observable.
No estimate on the polynomial risk is needed, since it is one for
constants. Letting $a\to1$ and invoking Corollary~\ref{cor:bodyfixed}
proves the assertion.
\end{proof}

\subsection{Two tests for the input}
Let $U$ be exponential of mean one and set $X=U-1$.
For $0<a<1/2$ normalize $e^{aU}$ and $e^{a(U+\sqrt t G)}$
to have mean zero and variance one. Their correlation tends to
$e^{-t/8}$ as $a\uparrow1/2$, by the elementary exponential and
Gaussian moment formulas. The first normalized function tends
weakly to zero against any fixed polynomial, since the unnormalized
mixed moment stays bounded and the norm tends to infinity.
Subtracting the polynomial projection and renormalizing proves
\begin{equation}\label{eq:exp}
                   \high_m(\Lo,t)\ge e^{-t/4}
                       \qquad(m\ge0,\ t>0).
\end{equation}
This holds for each $m$. In particular the right side is a lower
bound for the limit of the suprema as $m$ increases.

For high noise use the normalized Laguerre polynomial
$L_M(u)=\sum_{j=0}^M(-1)^j\binom Mj u^j/j!$.
It is orthogonal to lower degrees for the exponential law,
has norm one, and $\E L_M(U)U^M=(-1)^M M!$.
These identities follow by integrating by parts $M$ times using
$e^{-u} L_M(u)=(\dd/\dd u)^M(e^{-u}u^M)/M!$.
Consequently
\[
  \E L_M(U)(U+\sqrt t G)^M=(-1)^M M!,\qquad
  \|U+\sqrt t G\|_{2M}\le C(M+\sqrt{tM}) .
\]
Using this polynomial observation gives
\begin{equation}\label{eq:laglow}
           \high_m(\Lo,t)\ge(c M/t)^M\qquad(t\ge M).
\end{equation}

\begin{proof}[Completion of Theorem~\ref{thm:rates}]
For $t\le M$, $F(M,t)$ lies between $t/2$ and $t$.
For $t\ge M$ it is comparable to $M(1+\log(t/M))$.
Thus \eqref{eq:exp} and \eqref{eq:laglow} give the lower bound in
\eqref{eq:Lrate}. For $t\ge1$ we have $J_t(w)\ge w/4$ on $[0,1]$,
so Proposition~\ref{prop:linear} gives the assertion for linear
signals on bodies, adjusting $C$ since $F(M,t)\ge\log2$.
The upper bound follows from Proposition~\ref{prop:univ} with
$P=D=25$ and $\log(1+x/25)\ge\log(1+x)/25$. The strongly
log-concave assertions were proved in Sections~\ref{sec:graded}
and~\ref{sec:strong}.
\end{proof}

\smallhead{At small noise}
For any $m\ge1$, the universal excess error for linear targets is
at most $t/(1+t)$ by the linear rule. The explicit lower bound
$J_t(e^{-t/4})$ is asymptotic to $4t/5$ as $t\downarrow0$.
Both statements hold uniformly over degrees, with the dimension free
to vary.

%% file: slope.tex
\section{The optimal constant at a fixed noise level}\label{sec:slope}
For $t>0$ define
\[
  \mathcal E_t(f)=\sum_{j\ge1}\frac{t^{j-1}}{j!}\E\|D^j f\|^2,\qquad
  p(t)=\sup_{\mu\in\Lo,f}\frac{\Var f}{\mathcal E_t(f)},\qquad
  d(t)=\sup_{\mu\in\Lo,f:\,\E\nabla f=0}\frac{\Var f}{\mathcal E_t(f)} .
\]
Use nonconstant polynomials. Write $\eta(t)=\gap_0(\Lo,t)$ for
the largest squared correlation of an input and an output statistic,
optimized over laws as well as over statistics. The next result gives
an exact identity at each noise level and then a bound for individual
input laws.

\begin{thm}\label{thm:slope}
One has
\begin{equation}\label{eq:slope}
     \frac{t\eta(t)}{1-\eta(t)}=p(t)=1+d(t).
\end{equation}
For each $\mu\in\Lo$ and centered $h\in L^2(\mu)$, with
$h_1=\grade_1^\mu h$,
\begin{equation}\label{eq:split}
  \|A_t h\|_2^2\le
     \frac{p(t)}{p(t)+t}\|h_1\|_2^2+
     \frac{d(t)}{d(t)+t}\|h-h_1\|_2^2 .
\end{equation}
The first coefficient is necessary even for uniform laws on convex
bodies. As $t\downarrow0$, $p(t)$ increases to the universal Poincar\'e
constant of $\Lo$ in the variance convention.
\end{thm}
\begin{proof}
The first equality in \eqref{eq:slope} follows by applying
\eqref{eq:fock} to centered polynomial tests and using density.
All constants are finite by \eqref{eq:PD}. Write $b=\E\nabla f$
and $u=f-b^\top X$. Then
$\mathcal E_t(f)=|b|^2+\mathcal E_t(u)$.
By the triangle inequality and Cauchy--Schwarz,
$\Var f\le(1+d(t))\mathcal E_t(f)$.

Conversely, take $u$ centered with mean-zero gradient and put
$v=\Var u$, $q=\mathcal E_t(u)$. Restriction to a large ball,
a small quadratic tilt and whitening approximate any fixed law
and polynomial, subtracting the new mean slope at each step.
Construct the suspension of \eqref{eq:sus} using
$F=N^{-1/2}\sum_i u(X_i)$, $T=F+\xi$ before standardization.
Let $r=\Var\xi$. Use the polynomial $F+cT$ on the enlarged space
and evaluate $\mathcal E_t$ after whitening. Equivalently, contract
each derivative index in the original coordinates with the covariance
of the enlarged law. For $j\ge2$ all derivatives are in the base
variables and the base covariance is the identity. The first-derivative
cross term vanishes because $\E\nabla F=0$, regardless of
$\Cov(X_i,T)$. Thus
\[
  \Var(F+cT)=(1+c)^2v+c^2r,\qquad
  \mathcal E_t(F+cT)=q+c^2(v+r).
\]
Choose $c=q/v$ and let $r\to0$, taking $N$ sufficiently large.
The ratio tends to $1+v/q$. This proves \eqref{eq:slope}.

For a centered polynomial $f$, the definition of $d=d(t)$ gives
\[
 \mathcal E_t(f)\ge |b|^2+\frac{\|f-b^\top X\|_2^2}{d}
     \ge \frac{\|\grade_1^\mu f\|_2^2}{1+d}
          +\frac{\|f-\grade_1^\mu f\|_2^2}{d}.
\]
The second step minimizes over all slopes. Insert this in
$\|g\|_2^2=\|f\|_2^2+t\mathcal E_t(f)$ for $f=P_tg$ and dualize
to obtain \eqref{eq:split}. Proposition~\ref{prop:linear} at $m=0$
gives the necessity assertion.

Finally $p(t)$ is decreasing in $t$, and bounded above by the
universal Poincar\'e constant. For the reverse limiting inequality
one may take smooth tests on compact supports and laws restricted
to large balls as above. On each fixed ball the test and its first
derivatives can be approximated uniformly by polynomials, for example
by first smoothing by a Gaussian and then taking Taylor polynomials.
Now $\mathcal E_t(f)\to\E|\nabla f|^2$ for the fixed polynomial.
\end{proof}

The proof of the identity $p(t)=1+d(t)$ uses only additivity over
independent copies and invariance of derivatives above first order
under adding a linear function. Thus the same identity holds if
$t^{j-1}/j!$ is replaced by any nonnegative sequence with first
term one. A common upper bound on the degree of the two test classes is allowed as well for degree at least two. For a cap of one, use the convention that the restricted constant for the centered-gradient class is zero.

%% file: moments.tex
\section{An operator expansion at high noise}\label{sec:expansion}
We now use the signal-to-noise parameter $s=1/t$.
The observation is equivalently $\sqrt s X+G$.
For centered functions in $L^2(\mu)$ write
\[
 K(s)=A_{1/s}^*A_{1/s},\qquad
 K^{[m]}(s)=A_{1/s}^*\proj_{\le m}^{\nu} A_{1/s},\qquad
 C_j h=\E_\mu h\,\mathcal A_j^\mu .
\]
Then $\|K(s)-K^{[m]}(s)\|=\gap_m(\mu,1/s)$.
The following expansion applies to nonlinear signals, including
ones that vary with the input law or the noise level.

\begin{thm}\label{thm:expansion}
For each $\mu\in\Lo$ there exist finite-rank self-adjoint operators
$K_j$ on $L^2_0(\mu)$ such that, for every $m\ge0$ and $s>0$,
\begin{equation}\label{eq:gevrey}
 \left\|K(s)-\sum_{j=1}^m s^j K_j\right\|
             \le (C s)^{m+1}(m+1)! .
\end{equation}
The constant is universal. The coefficients through order $m$ are
the Taylor coefficients of $K^{[m]}$ at zero. In particular
\begin{equation}\label{eq:two-co}
        K_1=\grade_1^\mu,\qquad
        K_2=\tfrac12 C_2^*C_2-\grade_1^\mu .
\end{equation}
For each fixed $M=m+1$ one has, uniformly in the input law,
\begin{equation}\label{eq:one-more}
       K(s)-K^{[m]}(s)=
        \frac{s^M}{M!}\,C_M^*C_M+O_M(s^{M+1})
\end{equation}
in operator norm as $s\downarrow0$.
\end{thm}
\begin{proof}
Fix $m\ge1$ and put $z=\sqrt s$. Parameterize centered polynomials
of the form $f=P_{1/s}g$, $\deg g\le m$, by
\[
    f(x)=\sum_{j=1}^m \frac{z^j}{\sqrt{j!}}
                  \ip{\mathcal A_j^\mu(x)}{v_j},
          \qquad v_j\in\operatorname{Sym}^j\R^n .
\]
The top homogeneous coefficients give invertible triangular coordinates.
Under the norm \eqref{eq:fock} this is the squared norm of the
array of derivatives $z^{-k} D^k f/\sqrt{k!}$ for $0\le k\le m$.
The array consists of the deterministic entries $v_k$ for $k\ge1$
plus a strictly triangular operator $U(z)v$ with centered entries.
For $k<j$ its blocks are
\[
 U_{kj}(z)v_j=
  \sqrt{\frac{j!}{k!}}z^{j-k}
       \frac{\mathcal A_{j-k}^\mu\mathbin{\lrcorner} v_j}{(j-k)!},
\]
where the contraction leaves $k$ slots. By \eqref{eq:appellbound}
applied to each remaining component, their norms are at most
$q^{j-k}$ with $q=|z|\sqrt{Pm}$. Hence $\|U(z)\|\le q/(1-q)$
for $q<1$, by summing the norms on successive diagonals. In
particular there is no dependence on the number of tensor entries.

Write $B(z)$ for the row $k=0$ of $U(z)$ and
$R(z)=I+U(z)^\top U(z)$. Here transposes of real operators are
extended complex linearly when $z$ is complex.
The orthogonality of centered and constant entries and the variational
formula for a projection give
\begin{equation}\label{eq:gram}
         K^{[m]}(s)=B(z)R(z)^{-1}B(z)^\top .
\end{equation}
Indeed, for real $z>0$ the denominator in squared correlation with
the test is $\ip{v}{Rv}$ and the numerator is
$\ip{h}{Bv}^2$. The formula is even in $z$ by the signs $(-1)^j$
on the columns and $(-1)^k$ on the rows. For $q\le1/4$ it is
analytic and bounded by one in norm, using the Neumann series.
Thus it is analytic in $s$ on a neighborhood of the closed disk
of radius $(16Pm)^{-1}$.

By Proposition~\ref{prop:univ} with $D=P$,
\begin{equation}\label{eq:poly-rem}
      \|K(s)-K^{[m]}(s)\|\le(Ps)^{m+1}(m+1)!.
\end{equation}
The Taylor coefficients of successive polynomial approximants
therefore agree through the smaller degree. Define $K_j$ by
these consistent coefficients. Cauchy's estimate on the preceding
disk gives $\|K_j\|\le(16Pj)^j$ by taking $m=j$.
For $0<s\le(32Pm)^{-1}$ the Taylor remainder of \eqref{eq:gram}
is bounded by $2(16Pms)^{m+1}$. Together with \eqref{eq:poly-rem}
this implies \eqref{eq:gevrey}, using $k^k\le e^k k!$.
For larger $s$, bound $\|K(s)\|$ by one and the partial sum by
$\sum_{j=1}^m(16Pms)^j$. Since $32Pms>1$, the same result holds
after increasing the absolute constant. For $m=0$ use
\eqref{eq:poly-rem} directly.

It remains to identify the contribution of the last block.
In the degree-$M$ matrix $R$, the $(i,j)$ block of $R-I$
is $O_M(z^{|i-j|+2})$, because the shared rows satisfy
$k\le\min(i,j)-1$. The inverse of the leading block of $R$ has
the same estimate after subtraction of the identity, by its Neumann
series. On eliminating the first $M-1$ columns the residual last
column in the numerator of \eqref{eq:gram} equals
\[
        z^M C_M^*/\sqrt{M!}+O_M(z^{M+2}).
\]
In fact column $i<M$ has order $z^i$, while the coefficient
subtracted with it has order at least $z^{M-i+2}$.
The Schur complement is $I+O_M(z^2)$. The block inverse formula
now gives \eqref{eq:one-more} using \eqref{eq:poly-rem} at $M$.
All the block estimates are uniform by \eqref{eq:appellbound}.
The linear approximation is $K^{[1]}(s)=s\grade_1^\mu/(1+s)$
by isotropy. Taking $M=2$ proves \eqref{eq:two-co}.
\end{proof}

\subsection{Worst direction and average direction}
For $j\ge1$ define
\[
         b_j^*=\sup_{\mu\in\Lo}\|C_j\|.
\]
For every fixed $M=m+1$ the leading coefficient in
\eqref{eq:one-more} can be attained in the supremum by linear
targets alone, as expressed by
\begin{equation}\label{eq:linearcoef}
  \lim_{t\to\infty}t^M\gap_m(\Lo,t)
   =\lim_{t\to\infty}t^M\gap_m^{\lin}(\Bu,t)
   =\frac{(b_M^*)^2}{M!}.
\end{equation}
Here is a short proof of the linear reduction for these tensors.
The same reasoning appears in the companion manuscript
\cite{Companion}. Suspend a centered unit $h$ as in
Proposition~\ref{prop:linear} without requiring orthogonality to
the linear functions. Whiten the enlarged law. The original base
coordinates form an orthonormal family of linear observables, since
their covariance is the identity. The standardized $T$ is also a unit
linear observable and may have components in their span.
Restricted to the original coordinates of the base, the generating
function for the Appell pairing with $T$ is
\[
  \frac{\E T \exp(\sum_i z_i^\top X_i)}
       {\E\exp(\sum_i z_i^\top X_i)}
    =\frac{a}{\sqrt N}\sum_i
     \frac{\E h(X)e^{z_i^\top X}}{\E e^{z_i^\top X}} .
\]
Its derivative of order $j$ has $N$ disjoint blocks and norm
$a\|C_j h\|$. Restriction to an orthonormal family can only decrease
the full tensor norm. Approximate as in Proposition~\ref{prop:linear}
and let $a\to1$. Thus the supremum of $\|C_j h\|$ is unchanged
by restricting to unit linear $h$. Uniformity in \eqref{eq:one-more}
and Corollary~\ref{cor:bodyfixed} prove \eqref{eq:linearcoef}.

For $M=2$ isotropy gives $\mathcal A_2=XX^\top-I$.
Letwin's bound \cite{Letwin},
$\Var(X^\top QX)\le8\tr Q^2$ for symmetric $Q$, gives
$(b_2^*)^2=8$ by duality and the centered exponential example.
More generally, for exponential $U$ of mean one the Appell
polynomial is $U^j-jU^{j-1}$, unchanged after centering the law
and the argument together. Its squared norm is $j^2(2j-2)!$, so
\[
         j^2(2j-2)!\le (b_j^*)^2\le (j!)^2 P^j .
\]
In particular the factorial order in the uniform polynomial
error estimate \eqref{eq:poly-rem} cannot be replaced by an
exponential in $m$ alone.

\begin{cor}\label{cor:dir}
As $s\downarrow0$ one has
\begin{align}
 \sup_{\mu\in\Lo,\ |e|=1}
       \|\E[e^\top X\mid \sqrt s X+G]\|_2^2
       &=s+3s^2+O(s^3),\label{eq:dir}\\
 \sup_{\mu\in\Lo}\frac1n
       \E|\E[X\mid \sqrt s X+G]|^2
       &=s+s^2+O(s^3).\label{eq:trace}
\end{align}
The first supremum is also the squared operator norm maximized over
all centered unit signals and laws. The same first supremum is
obtained with uniform convex bodies.
\end{cor}
\begin{proof}
On a linear signal the coefficient in \eqref{eq:two-co} is
$\|C_2 h\|^2/2-1$. Its supremum is $3$ by the preceding argument.
Use Proposition~\ref{prop:linear} at $m=0$. For the average of
the linear signals the coefficient is
$\|\E X^{\otimes3}\|^2/(2n)-1$. The sharp bound
$\|\E X^{\otimes3}\|^2\le4n$ of Chen and Klartag \cite[Theorem 1.2]{CK}
gives one, attained by products of centered exponential variables.
The operator error in \eqref{eq:gevrey} stays uniform under normalized
trace.
\end{proof}

%% file: lipschitz.tex
\section{What independent copies preserve}\label{sec:lipschitz}
Two elementary observations explain the role of dimension in
polynomial approximation. They also apply to other classes of
probability laws closed under products.

\begin{prop}\label{prop:tensor}
Fix a class of laws closed under independent powers, with polynomials
dense in $L^2$. The best uniform constants $C$ in
\begin{align}
 (m+1)\|(I-\proj_{\le m})f\|_2^2
       &\le C\E|\nabla f|^2 \qquad(m\ge0),\label{eq:weak}\\
 \sum_{j\ge1}j\|\grade_j f\|_2^2
       &\le C\E|\nabla f|^2 \label{eq:number}
\end{align}
coincide. Smooth functions in $L^2$ with square-integrable gradient
suffice, with extension by completion.
\end{prop}
\begin{proof}
Only \eqref{eq:weak} to \eqref{eq:number} requires proof.
Take $\|f\|_2=1$. Give an integer random variable $J$ the probabilities
$\Pbb(J=j)=\|\grade_j f\|_2^2$. Under the product law, the degree
distribution of $\prod_{i=1}^N f(X_i)$ is that of $\sum_i J_i$
for independent copies. Indeed tensor products of the graded
orthogonal spaces decompose the total-degree filtration, since
products of monomials span it. The product test has gradient energy
$N\E|\nabla f|^2$. For $0<a<\E J$ use $m=\lfloor Na\rfloor$ in
\eqref{eq:weak} and divide by $N$. The tail probability tends to one
by the law of large numbers, using truncation when the mean is infinite.
Thus $a\le C\E|\nabla f|^2$, proving the result.
\end{proof}

\begin{prop}\label{prop:lip}
Let $\mathcal C$ be a class of full-dimensional log-concave laws
closed under independent powers. For each fixed $m\ge0$,
\begin{equation}\label{eq:Lip}
 \sup_{\mu\in\mathcal C,\ \Lip(f)\le1}
       \|(I-\proj_{\le m})f\|_2^2
   =\sup_{\mu\in\mathcal C,\ \E_\mu|\nabla f|^2\le1}
       \|(I-\proj_{\le m})f\|_2^2 .
\end{equation}
The right side may be taken over locally Lipschitz functions
in $L^2$ of the displayed energy.
\end{prop}
\begin{proof}
The forward inequality follows from differentiability almost
everywhere. For the other direction it suffices to take a centered
smooth function $f$ that is constant outside a compact set. Cutoff,
mollification and rescaling give this reduction, since the density is
locally bounded. Put $F_N=N^{-1/2}\sum_i f(X_i)$ and
$q=\E|\nabla f|^2\le1$. The squared approximation error is unchanged
by this averaging. The residual is the sum of the independent
residuals divided by $\sqrt N$ and is orthogonal to every product
of total degree at most $m$.

Fix $\eps>0$ and $L>0$. On the subset
\[
  \{|F_N|\le L,\quad|\nabla F_N|\le\sqrt q+\eps\}
\]
the function $F_N$ is $(\sqrt q+2\eps)$-Lipschitz for large $N$.
For distances at most $2L/\eps$ use Taylor's formula and the bound
$\|D^2F_N\|_{\op}\le \|D^2 f\|_{\infty,\op}/\sqrt N$.
At larger distances use the range bound. Extend with the same
Lipschitz constant by taking the infimum of upper cones based at
points of the subset, and clip to $[-L,L]$. The squared gradient
length of $F_N$ tends in probability to $q$. The fourth moment
$\E F_N^4$ stays bounded by independence and centering.
Thus the $L^2$ difference from the extension tends to zero as
first $N\to\infty$ in upper limit and then $L\to\infty$.
Dividing by $1+2\eps$ and taking $\eps\downarrow0$ proves
\eqref{eq:Lip}.
\end{proof}

For the class of products of centered exponential laws the value
in \eqref{eq:Lip} is exactly $4$ for every $m$. In one dimension
\[
 \int_0^\infty (f(x)-f(0))^2e^{-x}\dd x
           \le4\int_0^\infty f'(x)^2e^{-x}\dd x
\]
by integration by parts and Cauchy--Schwarz. This bounds the variance
and tensorizes by conditional variance. Conversely the normalized
exponentials in \eqref{eq:exp} have gradient energy tending to $1/4$
and projection on $\Pol_m$ tending to zero. Proposition~\ref{prop:lip}
gives the claim for Lipschitz tests. In $\St$ the corresponding
value is exactly $1/(m+1)$ by Theorem~\ref{thm:hermite}, testing
a Gaussian Hermite polynomial and again using
Proposition~\ref{prop:lip}.

%% file: criterion.tex
\section{A characterization at one noise level}\label{sec:criterion}
The input side of the channel gives a criterion for the Gaussian
approximation rate. It suffices to check a single positive noise
variance. No curvature lower bound is assumed in this criterion.

\begin{thm}\label{thm:criterion}
Let $\mathcal C$ be a class of full-dimensional log-concave laws
closed under independent powers and under the operation
$X\mapsto (X+\sqrt t G)/\sqrt{1+t}$ for $t>0$. Let $C_*$ denote
the common optimal constant in \eqref{eq:weak} and \eqref{eq:number},
possibly infinite. Then
\begin{equation}\label{eq:criterion}
  \frac1{C_*}=\sup_{t>0}\frac{\beta(t)}{t}
             =\lim_{t\downarrow0}\frac{\beta(t)}{t},
 \qquad
 \beta(t)=\inf_{m\ge0}\frac{-\log\high_m(\mathcal C,t)}{m+1}.
\end{equation}
Specifically, with $1/\infty=0$,
\begin{equation}\label{eq:profile}
       \frac{\log(1+t)}{C_*}\le\beta(t)\le\frac{t}{C_*}.
\end{equation}
Consequently $C_*<\infty$ if and only if for some $t_0>0$ and
$b>0$ one has $\high_m(\mathcal C,t_0)=O(e^{-bm})$.
The same characterization holds for \eqref{eq:weak} restricted to
$1$-Lipschitz tests with the right side replaced by $C$.
\end{thm}

\begin{proof}
We first prove a general observation about products. Suppose at some
$t$ and for all laws in the class,
$\high_m(\mu,t)\le K e^{-b(m+1)}$ for all $m\ge0$,
with $b>0$. For $g\in L^2(\nu)$ of norm one put
$a_j=\|\grade_j^\mu P_t g\|_2^2$. The sum of the $a_j$ is at
most one. By taking adjoints the tail from $m+1$ onward is bounded
by $K e^{-b(m+1)}$. Apply the same bound to $g^{\otimes l}$ on
$l$ independent copies. The new sequence is the $l$-fold convolution
of $(a_j)$, by the total-degree decomposition. For $0<b'<b$ it
follows that
\[
  \left(\sum_{j\ge0}e^{b'j}a_j\right)^l
         \le 1+K\sum_{j\ge1}e^{-(b-b')j}.
\]
Take $l$th roots, let $l\to\infty$, then $b'\uparrow b$.
Weighted duality yields the full operator bound
\begin{equation}\label{eq:character}
 \|A_t h\|_2^2\le\sum_{j\ge0} e^{-bj}\|\grade_j^\mu h\|_2^2
                      \qquad(h\in L^2(\mu)).
\end{equation}
In particular the multiplicative constant $K$ disappears. Conversely
\eqref{eq:character} implies the original tail bound with $K=1$.

We use two heat flow facts of Klartag and Putterman \cite{KP}, also
discussed in \cite[Proposition 1.5]{BK}. For fixed $h$ the function
$N(u)=\|A_u h\|_2^2$, with $N(0)=\|h\|_2^2$, is logarithmically
convex, and
\[
       N'(u)=-\E|\nabla A_u h(X+\sqrt u G)|^2
       \qquad (u>0).
\]
Here and below the gradient acts on the observation argument. One
can first use smooth tests, with the identities on compact intervals
of positive times. Logarithmic convexity follows from monotonicity of
the ordinary Rayleigh quotient, and passes to $L^2$ limits by
contractivity. When polynomial orthogonality is needed, subtract
the low-degree projection from each approximant.

Fix $t>0$ and $0<b<\beta(t)$. By log convexity, for $0<u<t$ and
$h\perp\Pol_m$, one has
$N(u)\le e^{-b(m+1)u/t}N(0)$. Apply the product observation at $u$.
For any smooth compactly supported $h$, the estimator
$h(X+\sqrt u G)$ gives
\[
 \sum_{j\ge0}\frac{1-e^{-bju/t}}{u}\|\grade_j^\mu h\|_2^2
   \le \frac{N(0)-N(u)}{u}
   \le \frac{\E|h(X+\sqrt u G)-h(X)|^2}{u}.
\]
The right side tends to $\E|\nabla h|^2$. Fatou's lemma and
approximation prove \eqref{eq:number} with $C=t/b$. This gives
the upper bound in \eqref{eq:profile}, including $C_*=\infty$.

Conversely, suppose $C_*<\infty$ and take $h\perp\Pol_m$.
Then $A_u h$ is perpendicular to output polynomials through degree
$m$. Normalizing the observation by $\sqrt{1+u}$ preserves its
degree filtration. By the closure hypothesis and \eqref{eq:weak},
\[
         N'(u)\le-\frac{m+1}{C_*(1+u)}N(u).
\]
Integration gives the lower bound in \eqref{eq:profile}. This proves
\eqref{eq:criterion}, and the single-time conclusion follows from
\eqref{eq:character}. Finally use Proposition~\ref{prop:lip} for
each $m$.
\end{proof}

\smallhead{A question about the hypothesis}
Bizeul and Klartag \cite[Theorem 1.2]{BK} show that
\eqref{eq:weak} implies a logarithmic Sobolev bound for log-concave
laws. Does a common logarithmic Sobolev bound suffice for
\eqref{eq:number} with a dimension-free constant? A class defined by
a bound on the logarithmic Sobolev constant at least as large as
the standard Gaussian constant has both closure properties in
Theorem~\ref{thm:criterion}, by tensorization and linear projection.
Thus one can equivalently ask for exponential suppression of
high-degree input signals at one noise level in that class.